\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,top=0.97in,bottom=0.94in,left=1in,right=1in,headheight=14pt,headsep=14pt,footskip=29pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,booktabs}
\definecolor{ink}{HTML}{102E50}
\definecolor{accent}{HTML}{175379}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,pdfauthor={Nicholas Beauchamp},pdftitle={The adaptivity gap for monotone DNF by term count}]{hyperref}
\makeatletter
\def\ps@dossier{\def\@oddhead{\sffamily\footnotesize\color{ink}\textbf{BEAUCHAMP}\ \ / \ \ MONOTONE DNF\hfill PREPRINT V2\ \ \textbar\ \ 29 DEC 2026}%
\def\@oddfoot{\sffamily\footnotesize\color{ink}Stochastic Boolean function evaluation\hfill \thepage}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.3ex plus -0.4ex minus -0.2ex}{0.7ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newcommand{\heading}[1]{{\color{ink}\LARGE\bfseries #1\par}\vspace{2pt}}
\newcommand{\E}{\mathbb E}
\newcommand{\lab}[1]{{\sffamily\bfseries\color{accent}#1}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\gap}{\mathcal G}
\begin{document}
\heading{The adaptivity gap for monotone DNF by term count}
{\large Nicholas Beauchamp}\hfill {\sffamily\small Version 2, 29 December 2026}\par
{\small\href{https://orcid.org/0009-0003-4940-3863}{ORCID 0009-0003-4940-3863}}\par\smallskip

\textbf{Abstract.} We study exact evaluation of monotone DNF on independent fair bits with unit test costs. For $d=\log_2 n$ and $M\ge n$, the largest ratio of fixed-order to adaptive expected cost on at most $n$ variables and $M$ terms is of order $(n/d)\min\{1,(\ln d+\ln(M/n))/\sqrt d\}$. Here every test in the prefix is charged. Without a term cap, we determine the effect of choosing among $m$ orders and making $g$ extra tests. The worst ratio has order $\max\{1,n/(d+\log_2 m+g)\}$ even when irrelevant tests are free. A finite construction formalized in Lean gives the lower bounds for this second result.

\section{The question and the answers}
An alternative succeeds when all its required bits are one. A monotone DNF is a disjunction of such alternatives, called terms. They may share bits. A test reveals one bit, independently fair, at unit cost. Both strategies know the formula and stop only when every completion gives the same answer. Write $A$ for the minimum expected cost of a decision tree and $B$ for that of a permutation. A permutation pays for every test up to its stopping point, including any made irrelevant along the way. Only tests are charged. Randomization cannot improve these optima, by averaging.

Hellerstein, Kletenik, Liu and Witter~\cite{hklw} obtain a gap of order $n/\log n$ using negations and a linear number of terms. They ask in Section~5 for a matching monotone lower bound. The answer depends on whether one keeps their term budget.

\lab{Theorem 1 (term count).} Let $\gap(n,M)$ be the maximum of $B/A$ over nonconstant monotone DNF on at most $n$ bits with at most $M$ terms. Write $d=\log_2 n$ and use $\ln$ for natural logarithms. Uniformly for integers $M\ge n$ and sufficiently large $n$,
\[
  \gap(n,M)=\Theta\!\left(\frac n d\min\!\left\{1,\frac{\ln d+\ln(M/n)}{\sqrt d}\right\}\right).
\]
Thus $M=\Theta(n)$ gives order $n\ln d/d^{3/2}$. The full order $n/d$ is attained precisely when $\ln(M/n)=\Omega(\sqrt d)$. In particular $M=n^{1+\epsilon}$ suffices for any fixed $\epsilon>0$.

\lab{Theorem 2 (choice of orders, informal).} Give the evaluator $m$ fixed orders and $g$ exceptions. Even if it can choose the best order and exceptions for each input and skip irrelevant tests, the worst ratio to $A$ has order
\[
  \max\!\left\{1,\frac{n}{\log_2 n+\log_2 m+g}\right\}.
\]
This comparison has no term cap. Section~6 specifies what a choice may certify. Sections~7--8 prove it independently of the term-count estimates. For one order this gives another proof of the requested lower bound, with the finite construction checked in Lean.

An implementable consequence follows in Section~9. If a procedure must commit to an order after $k$ adaptive tests, the worst ratio has order $\max\{1,n/(d+k)\}$. A constant-factor guarantee for arbitrary monotone DNF requires a linear allowance of adaptive tests.
\newpage
\section{From an adaptive tree to one permutation}
Fix an optimal tree which never repeats a query. Put $r=\lfloor d/4\rfloor$. First listing all variables that can occur in its first $r$ tests uses at most $2^r$ positions. The probability the tree continues is at most $A/r$. Appending the rest in any order gives $B\le 2^r+nA/r$. Since $A\ge1$, this proves the universal upper bound $O(n/d)$ even without monotonicity.

Write $R=M/n$. It remains to consider $1\le R\le\exp(\sqrt d)$. Set
\[
 T=\lceil d^4\rceil,\qquad \delta=d^9/n,\qquad
 \tau=1/(R d^8),\qquad h=200\ln(1/\tau)/d.
\]
For sufficiently large $n$, $0<h\le1/4$. We shall make a short list that resolves all but $O(hA/\sqrt d)$ of the inputs. The main device is a pair of perturbations used only in the proof. An accepting transcript from below and a rejecting transcript from above supply certificates on the original input.

\lab{Keep the first answers.} Run the tree on a fair input $X$ for $r$ steps, or to termination if earlier. If it has stopped, set $Y^+=Y^-=X$. Otherwise, condition on the prefix $u$. The unseen bits are still independent and fair. On these bits alone, independently turn each zero to one with probability $2h$ to make $Y^+$, or each one to zero at the same rate to make $Y^-$. Then $Y^-\le X\le Y^+$, and the suffix inputs have independent biases $1/2\pm h$ toward one. The same tree sees the same prefix.

For either sign, the relative entropy in nats from the fair conditional transcript to the tilted one is $-a_u\ln(1-4h^2)/2$, where $a_u$ is the expected remaining fair depth. Indeed, sum the log likelihood ratios at the visited nodes. Given each past, the next fresh bit contributes the same conditional expectation. Pinsker's inequality gives transcript total variation $O(h\sqrt{a_u})$. With $p_u$ the fair probability of a nonterminal prefix of length $r$, Cauchy--Schwarz gives
\[
 \sum_u p_u\sqrt{a_u}\le
 (\Prb(\mathrm{depth}>r)\sum_u p_u a_u)^{1/2}\le A/\sqrt r.
\]
By monotonicity the probability of a changed verdict in this coupling is the absolute difference of the two acceptance probabilities, bounded by the transcript variation. After averaging over prefixes, the probability of depth above $T$ under the perturbed law is at most $A/T$ plus the same variation bound. Hence either tilted run fails to finish with the original answer by $T$ with probability $O(A/T+hA/\sqrt r)$.

\lab{A one-bit estimate.} Here are details of the small-set estimate we need, in the spirit of product hypercontractivity~\cite{odonnell}. Let $Kf(x)=\E[f(Y)\mid X=x]$ for one unexposed bit and either sign, and $p=2-h$. The input norm of $f$ is taken under the biased law of $Y$, the output norm under the fair law of $X$. For nonnegative $f$,
\begin{equation}\label{one}
 \|Kf\|_2^2=b^2+\frac{1-2h}{1+2h}\operatorname{Var}(f)\le\|f\|_p^2,\qquad b=\E f(Y).
\end{equation}
The identity follows by subtracting the two conditional means. For the inequality assume $\|f\|_2=1$ by scaling, the zero case being immediate. Both atom masses are at least $1/4$, so $f\le2$ and $b\ge1/2$ by $f^2\le2f$. On $[0,2]$ the second derivative of $x^p$ is bounded below by $p(p-1)2^{p-2}$ in the interior. Taylor about $b$ with continuity at zero, then the supporting line of $s^{2/p}$ at $b^p$, give
\[
 \|f\|_p^2\ge b^2+(p-1)(b/2)^h\operatorname{Var}(f).
\]
The coefficient is at least $(1-h)4^{-h}\ge1-(1+\ln4)h\ge(1-2h)/(1+2h)$, since $1+\ln4\le4/(1+2h)$. \par\smallskip
\lab{Products.} For two blocks first use the second block bound for each fixed first output. The resulting mixed norm $L^2_{X_1}(L^p_{Y_2})$ is bounded by $L^p_{Y_2}(L^2_{X_1})$ by Minkowski since $p\le2$. Use the first block bound and induct.

\newpage
\section{Sampling a decisive prefix}
\lab{Frequently queried variables.} Let $H$ consist of the first $r$ levels' variables and every bit queried by time $T$ with unconditional probability greater than $\delta$ in either tilted run. These probabilities average over $X$ and the perturbation, so $H$ is fixed before any tests. Then
$|H|\le2^r+2T/\delta$. Call the rest light. Fix a sign. Let $z_i(X)$ be the conditional probability, given the entire $X$, of reading light bit $i$ by time $T$ in this tilt. At any nonterminal prefix $u$, its tilted query probability $b_i$ given $u$ is at most $2^r\delta$ since $p_u=2^{-r}$. Apply~\eqref{one} on the unexposed coordinates to the indicator of this query. Then $\E[z_i^2\mid u]\le b_i^{2/p}$. Summing, using $\sum b_i\le T$ and averaging gives
\[
 \Prb(\exists i\notin H:\ z_i>\tau)\le
 \tau^{-2}T(2^r\delta)^{h/(2-h)}=o(d^{-4}).
\]
Here $2/p-1=h/(2-h)$, so that $\sum_i b_i^{2/p}\le T(2^r\delta)^{h/(2-h)}$ for the light indices. Stopped prefixes contribute zero. For large $d$, $2^r\delta\le \exp(-d/3)$ and the power contributes at most $\tau^{200/6}$.

\lab{Sampling terms and bits.} Outside a set of fair inputs of probability $O(A/T+hA/\sqrt r+d^{-4})$, both signs have all light marginals at most $\tau$ and each has conditional probability at least $1/2$ of finishing correctly by $T$. This follows by Markov's inequality for the two conditional failure probabilities. Fix such an $X$ when using these properties.

Independently of $X$, include $H$, then include each listed term of width at most $d^2$ independently with probability $1/(R d^4)$, taking all its variables. Also include each bit independently with probability $d^{-2}$. List the union first, without repetition, then the rest. Its expected initial size is at most $|H|+2n/d^2$.

\emph{True inputs.} Discard inputs with any true term longer than $d^2$, costing probability at most $M2^{-d^2}$. If $H$ does not certify truth, assign to each successful downward run one term it certified. Such a term exists by setting unseen bits to zero, and it is true on $X$. It contains a light bit. For each term choose one such bit. All runs assigned to the term read this bit, so their total conditional mass is at most $\tau$. Thus at least $1/(2\tau)$ distinct short terms are true. Independent sampling misses all of them with probability at most $\exp(-d^4/2)$, even if they overlap.

\emph{False inputs.} Over $X$ and the random bit list, the chance that any term longer than $d^4$ escapes a sampled zero is at most $M\exp(-d^2/2)$. Indeed each position independently supplies a sampled zero with probability $1/(2d^2)$. If a term of width at most $d^4$ has no zero in $H$, every successful upward rejection must read a zero of this term. That bit is also zero in $X$, so it is light. The conditional mass of such runs is at most $d^4\tau<1/2$, a contradiction. Thus every short term is already ruled out by $H$. This is where we use the upward perturbation. A zero in its transcript must have been zero before perturbation.

\lab{Finishing the estimate.} Both long-term error bounds are $o(d^{-4})$ since $\ln M=O(d)$. On unresolved inputs pay at most $n$ further tests. Averaging over the random list and then fixing a permutation of no greater expected cost gives
\[
 \frac BA \le O\!\left(\frac{n}{Ad^2}+\frac nT+\frac{nh}{\sqrt r}+\frac{n}{Ad^4}\right)
 =O\!\left(\frac{n(\ln d+\ln R)}{d^{3/2}}\right).
\]
Here $A\ge1$, $r=\Theta(d)$ and $\ln(1/\tau)=\ln R+8\ln d$. Taking the better of this estimate and the universal $O(n/d)$ estimate proves the upper bound.

\newpage
\section{Selectors and the linear term budget}
Let $N=2^D$ be the largest power of two with $N+8D\le n$, so $N=\Theta(n)$ and $D=d+O(1)$. Use $8D$ selector bits and at most $N$ other bits called payload. Each of $L$ labels has a set of $a$ selectors and a payload test. A label is active if all its selectors are one. We accept if some active label passes its test. We choose sets randomly to prove existence, then fix them before either strategy is optimized.

\lab{A band of selector weights.} With $w$ selector ones, each fixed $a$-set has conditional activation probability
$q(w)=\binom{w}{a}/\binom{8D}{a}$.
For $N/(2D)\le L\le N2^{\sqrt D}$, choose the largest $a$ with $Lq(4D)\ge1$. For large $D$,
\[
 D/2\le a\le 1.1D,\qquad 1\le Lq(4D)\le4.
\]
Indeed each successive factor of $q(4D)$ as $a$ increases is at most $1/2$ and at least $2/5$ through $\lceil D/2\rceil$ factors. Consequently $L(2/5)^{\lceil D/2\rceil}>1$ for large $D$, whereas $L2^{-1.1D}<1$. The next factor exceeds $1/4$. Through the next $\sqrt D$ layers of $w$, the ratio $q(w)/q(w-1)=w/(w-a)$ lies between $1.1$ and $1.4$.

Choose the $L$ selector sets independently and uniformly with replacement between labels. At fixed selector input the number active is binomial in this design. For an integer $k\to\infty$, $k\le\sqrt D$, consider the band $k/2\le w-4D\le k$. Its fair probability is $\Theta(k/\sqrt D)$, by Stirling's estimate at the centre and the consecutive binomial ratios (their product out to $\sqrt D$ is bounded below by a positive constant). Throughout the band the mean $\mu=Lq(w)$ satisfies
\begin{equation}\label{band}
 1.1^{k/2}\le\mu\le4\cdot1.4^k .
\end{equation}
By the variance bound $\operatorname{Var}\le\mu$, for each input the count belongs to $[\mu/2,2\mu]$ except with probability at most $4/\mu$. Averaging over band inputs and applying Markov, with probability $1-o(1)$ the design has this property on a $1-o(1)$ fraction of the conditional band measure. In contrast, after fixing the design, any specified set of labels has expected active count exactly its size times $q(w)$ under random selector inputs of weight $w$. This second assertion needs no independence among the fixed selector sets.

\lab{Disjoint blocks.} Set $k=\lfloor\log_2 D\rfloor$, $L=\lfloor N/k\rfloor$. Give each label a disjoint block of $k$ payload bits, all required. This gives $L$ terms. An adaptive tree reads the selectors and tries only active blocks, abandoning a block at its first zero and stopping at the first full success. Each fresh attempt costs less than two tests in expectation and succeeds with probability $2^{-k}$. Even without a cap on attempts, the total expectation is at most $8D+2^{k+1}=O(D)$.

Fix a design with the band property and any permutation before seeing the input. Reveal the selector values for free and consider its first $s=\lfloor Lk/1024\rfloor$ payload positions $Q$. These can touch at least $k/32$ positions in at most $L/32$ blocks. At each band weight the mean number of active blocks so touched is at most $\mu/32$. By Markov, except on at most $1/8$ of this layer, at most $\mu/4$ such blocks are active. Combining with the band property, on a fraction of the band bounded below uniformly in the order there are at least $\mu/4$ active blocks with fewer than $k/32$ observed bits, and at most $2\mu$ active blocks in total.

Conditional on such selectors, the lightly touched blocks have independent chances at least $2^{-k/32}$ of showing no zero in $Q$. The probabilities of no such survivor and of any actual success are bounded respectively by
\[
 \exp(-\mu 2^{-k/32}/4),\qquad 2\mu 2^{-k}.
\]
Both vanish by~\eqref{band}, since $\sqrt{1.1}>2^{1/32}$ and $1.4<2$. Thus with probability bounded away from zero on the band the answer is false but some term is still possible. Each permutation therefore pays at least $s$ on this unresolved event. Minimizing over permutations gives $B=\Omega(N k/\sqrt D)$. In particular the gap is $\Omega(n\ln d/d^{3/2})$.

\newpage
\section{Larger term budgets}
Keep the selector construction of Section~4. Now let $k\le\sqrt D$ tend to infinity, put $L=N2^k$, and independently give each label a uniform $k$-subset of the $N$ payload bits. Require at least $t=\lceil k/4\rceil$ of them to be one. For each label and each $t$-subset of its payload, use the conjunction of the label's selectors with that subset. This is a monotone DNF with at most $L\binom{k}{t}\le N2^{2k}$ terms. Payloads of different labels may overlap.

\lab{One design for all permutations.}

Take an absolute $c>0$ so small that $2c^{1/4}\le2^{-5}$. A fixed set $Q$ of $\lfloor cN\rfloor$ payload positions meets a label in at least $t$ places with probability at most $2^k c^t\le2^{-5k}$ by sampling without replacement. Indeed, the chance that any specified $t$ sample positions all fall in $Q$ is at most $c^t$, and there are at most $2^k$ choices. The labels are independent in the design. With probability $1-o(1)$ every such $Q$ hits fewer than $J=\lceil N2^{k/2}\rceil$ labels this way, since the failure probability is at most
\[
 2^N\binom LJ 2^{-5kJ}\le2^N(e\,2^{-9k/2})^J=o(1).
\]
Here we used $\binom LJ\le(eL/J)^J$ and took a union bound over all sets $Q$. This uniformity lets the permutation depend on the entire design. Fix both designs satisfying the simultaneous hit bound and the band property, then take $Q$ to be the first $\lfloor cN\rfloor$ payload positions of any such permutation.

\lab{A true answer without a certificate.} At each band weight the probability that $Q$ hits even one active label is at most $Jq(w)\le 8(1.4/\sqrt2)^k=o(1)$. This uses only the first moment over a random selector input of that weight. Yet success occurs with probability $1-o(1)$ on the band. The band property gives at least one active label except on a vanishing fraction. Given such selectors, the first active label fails its test with probability $\exp(-\Omega(k))$ by the binomial tail bound, since its bits are fair. Giving all selectors for free, an unhit prefix cannot certify truth, by setting unseen payload bits to zero. The fair probability of the band is $\Theta(k/\sqrt D)$, so $B=\Omega(Nk/\sqrt D)$.

\lab{Adaptive cost.} There exists a design with these properties and $A=O(D)$. Read the selectors, then check active labels in index order until success or exhaustion, charging $k$ per attempt even with overlaps. For the cost estimate average over the random payload sets. Condition on the selector sets and all bit values. Over the random payload design, the pass events for the active labels are then independent, even though the final, fixed formula can have overlaps. Except with probability $\exp(-\Omega(N))$ at least $2N/5$ payload bits are one. Then each attempt succeeds with probability bounded below by a constant by the hypergeometric variance bound (mean at least $2k/5$, variance at most $k$). A geometric sum bounds the average cost by $8D+O(k)+kL\exp(-\Omega(N))$. By Markov a constant fraction of designs have the required cost, while the other properties hold with probability tending to one.

\lab{Choice of the budget.} For $\log_2(M/n)\ge 2\log_2 D$, take $k=\lfloor\min(\sqrt D,\frac12\log_2(M/n))\rfloor$. Then $N2^{2k}\le M$ and $k=\Theta(\min\{\sqrt d,\ln(M/n)+\ln d\})$. For smaller budgets the linear example has $k=\lfloor\log_2 D\rfloor$ and already gives the required order. In both cases $k$ grows at least logarithmically in $D$, so the error estimates tend to zero uniformly. Dividing $B=\Omega(Nk/\sqrt D)$ by $A=O(D)$ proves the theorem.\hfill$\square$\par\smallskip

\lab{Counting literals.} The lower examples have width $O(\log n)$, so charging for literal occurrences multiplies the required budget by at most $O(\log n)$. Its logarithm changes by only $O(\ln d)$. Conversely a bound on occurrences also bounds the number of nonempty terms. The threshold for order $n/d$ therefore remains $n\exp(\Theta(\sqrt{\ln n}))$.

\newpage
\section{How many fixed orders suffice?}
Consider a team that prepares several test orders in advance. Even if it could pick the cheapest one for each case, how close could it come to a decision tree? A lower bound with such a choice applies to any actual rule for making it. We allow exceptions as well.

\lab{Two costs.} Fix a menu of at most $m$ permutations before seeing the input. On each input one may choose a menu entry and a set $E$ of at most $g$ positions anywhere in the formula. Pay for $E$ first and scan the chosen order, omitting $E$.
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\topsep}{2pt}
\item For $B_{m,g}$ pay for each position until the answer is determined.
\item For $C_{m,g}$ also skip any bit irrelevant to the residual function. A bit is relevant if two completions differing only there give different answers.
\end{itemize}
The choice may use the whole input, but only tested values can certify an answer. For each cost we minimize the expectation of the per-input minimum, over menus. This is an optimistic benchmark. For $x_1\vee x_2$ the better of the two orders costs $5/4$ on average, below $A=3/2$. A rule choosing between them would need information.

A skipped bit stays irrelevant after further restrictions. Thus for the purpose of deciding relevance we can reveal all preceding values. Giving additional values for free can only reduce the number of other tests. In particular $C_{m,g}\le B_{m,g}$, and $B_{1,0}=B$.

\lab{Theorem 2.} For $n\ge2$, $m\ge1$ and $0\le g\le n$, the maxima over nonconstant monotone DNF on at most $n$ bits satisfy, with absolute constants,
\[
  \max\frac{C_{m,g}}{A}
  \ \asymp\ \max\frac{B_{m,g}}{A}
  \ \asymp\ \max\!\left\{1,\frac{n}{d+\log_2 m+g}\right\}.
\]
Here $\asymp$ denotes equality of order up to constant factors. In particular, even $m=n^c$ orders for any fixed $c>0$ together with $O(\log n)$ exceptions leave the worst ratio of order $n/\log n$.

\lab{Upper bound.} Put $k=\lfloor\log_2 m\rfloor$. Truncate an optimal tree at depth $k$ and complete the sequence of tests on each root-to-leaf path to a permutation. There are at most $2^k$ such paths, including those ending before depth $k$. An input of depth $D\le k+g$ uses the matching prefix and at most $g$ tests from the rest of its path. The union certifies the answer at cost at most $D$. On deeper inputs charge $n$. By Markov,
\[
 B_{m,g}\le A+n\Prb(D>k+g)\le A\left(1+\frac{n}{k+g+1}\right).
\]
Taking the better of this and the one-order bound at the start of Section~2 proves the upper estimate. It applies to arbitrary Boolean functions.
\newpage
\section{One formula against many orders}
Write $r\ge16$, $1\le b\le 2^r$ for integers. Use $4r$ selector bits and $N=8rb$ payload bits arranged in $8r$ blocks of $b$. Identify inputs with the two sets $S,X$ of one positions. A row chooses one position in each block. Assign a row $F_a$ to each subset $a$ of selector positions. The formula accepts if
\[
 \exists a\subseteq S,\qquad |a|\ge 2r,\qquad |F_a\cap X|\ge 2r .
\]
The last condition expands as a disjunction over $2r$-subsets of a row. Thus the function is a nonconstant monotone DNF of width at most $6r$ and at most $2^{12r}$ terms.

\lab{An exact plan.} Read the selectors. If $|S|<2r$, reject. Otherwise read just $F_S$ and accept if it passes. On failure inspect everything remaining. For any fixed row, with $Z$ the number of its zeros, $\E 2^Z=(3/2)^{8r}$. Its failure probability is at most $(3/2)^{8r}/2^{6r}\le 2^{-r}$. Hence for every design the expected cost is at most $12r+N2^{-r}\le20r$.

\lab{Choosing the rows.} Put $K=2^{16}$. There is a design for which every payload set $Q$ of size at most $N/K$ meets at least $r$ entries in at most $N$ rows, counted by label. Indeed choose all entries independently and uniformly within their blocks. If $q_i$ is the fraction of block $i$ in $Q$, a random row satisfies
\[
 \E K^{|F_a\cap Q|}=\prod_{i=1}^{8r}(1+(K-1)q_i)
 \le (1+(K-1)/K)^{8r}\le 2^{8r}.
\]
Markov gives probability at most $2^{-8r}$ of $r$ hits. A union bound over $Q$ and sets of $N$ labels gives at most $2^N(2^{4r})^N 2^{-8rN}<1$. Fix a good design.

\lab{After choosing the orders.} Suppose $4mN\le 2^{2r}$. For any menu, expose the first $t=\lfloor N/K\rfloor$ payload positions of each order and call these sets $Q_j$. At most $mN$ labels have $r$ hits in some $Q_j$. Each label of size at least $2r$ is active with probability at most $2^{-2r}$. Thus with probability at least $1/4$ we have $|S|\ge 2r$ and every active row meets every $Q_j$ in fewer than $r$ positions. We used $\Prb(|S|\ge2r)\ge1/2$.

For such selectors, the row $F_S$ passes on at least half the payloads. Even with all selectors free, no $Q_j$ together with at most $r$ additional tests can then certify acceptance. Setting all unobserved payloads to zero rules out every row. If extra tests are omitted during the scan, after $c$ paid payload tests all of the original first $c$ positions are known and at most $r$ observed positions lie outside them. The average paid prefix therefore exceeds $N/(8K)$, even granting those extras for free.

\lab{Single-order specialization.} Take $b=2^r$ and $m=1$. The budget condition reduces to $32r\le2^r$ for $r\ge16$. Thus $B/A\ge 2^r/(20K)$ on $4r+8r2^r$ variables. This already gives order $n/\log n$ along this sequence. Successive sizes have bounded ratio, so padding by unused variables suffices between sizes.
\newpage
\section{Keeping a test relevant}
A long prefix alone says little about skipping. For example, consecutive disjoint blocks after the selectors in Section~4 already allow the adaptive cost bound when irrelevant tests are free. We add alternatives that rarely succeed but keep many tests relevant.

Take $r,b$ divisible by $16$, $N\ge K$, and the design from Section~7. Partition the payload into $b$ groups of $8r$ bits, each meeting every row in at most $r/2$ places. To do this, divide the $8r$ blocks into $16$ equal classes and the $b$ columns into sets of $16$. Take their Cartesian products. In addition to the old acceptance rule, accept if
\[
 |S|\ge2r\quad\text{and some group contains at least }7r\text{ ones}.
\]
The expanded DNF has width at most $9r$ and at most $2^{12r}(1+b)\le2^{14r}$ terms. The same adaptive plan works, with full evaluation of the new formula on deferral. A given group passes with probability at most $(3/2)^{8r}/2^{7r}\le2^{-2r}$ by the moment estimate applied to ones. With probability at least $3/4$ no group passes.

\lab{A witness for each early test.} Give all selectors for free. Take selectors satisfying the simultaneous conclusion of Section~7 and a payload with no passing group. These events are independent. Fix any menu entry $j$ and any exceptional set $E$ of at most $r/2$ payload positions. During the first $t$ payload positions, let $U$ consist of $E$ and the preceding payload positions. Consider a fresh bit $x$ of group $G$ with $|G\cap U|<r$.

Complete $G$ to exactly $7r-1$ ones with $x=0$. There is room even if all observed bits in $G$ are zero. Outside $G$, set unobserved bits to zero. No other group passes. All ones lie in $Q_j\cup E\cup G$, meeting each active row in fewer than $r+r/2+r/2=2r$ places. The function is false. Changing only $x$ now makes it true. This proves relevance whatever the actual value of $x$.

In a group with $q$ positions in the prefix, at least $\min(q,r)\ge q/8$ positions of the group must be charged, including exceptions even if they lie outside the prefix. Indeed, until $r$ positions in the group have been accounted for, every fresh one is relevant. Summing gives cost at least $t/8$, simultaneously for all choices. Since $t\ge N/(2K)$ and the joint event has probability at least $1/8$, the expected cost is at least $N/(128K)$.

\lab{Fitting the budget.} Round $\max\{16,d,\tfrac12\log_2(4mn),2g\}$ up to a multiple $r$ of $16$. If $n\ge8192r$, take $b=16\lfloor(n-4r)/(128r)\rfloor$. Then $n/2\le N\le n-4r$, $N\ge K$, $b\le 2^r$ and $4mN\le2^{2r}$. Hence $C_{m,g}/A=\Omega(n/r)$, and the same lower bound holds for $B_{m,g}/A$. Otherwise the target is bounded by an absolute constant and one required bit gives ratio one. This proves Theorem~2.\hfill$\square$
\newpage
\section{When can the evaluator commit to an order?}
The preceding benchmark lets an oracle choose among orders. It gives a sharp result for a procedure which must choose using only what it has learned.

\lab{Corollary (initial adaptive tests).} Allow up to $k$ adaptive tests, then choose a permutation of the remaining bits using the answers so far. The evaluator may stop when the answer is forced. With either convention on skipping, the largest ratio of the optimum expected cost to $A$ on monotone DNF on at most $n\ge 2$ variables is
\[
   \Theta\!\left(\max\!\left\{1,\frac{n}{\log_2 n+k}\right\}\right).
\]
For the upper bound, follow an optimal tree for $k$ tests, then use any order. This costs at most $A+nA/(k+1)$ in expectation. One can also use the single order of Section~2. For the lower bound, unfold any deterministic procedure to the point where it stops or commits. Prepend the tests along each path to its chosen order, completing the order arbitrarily after an early stop. This gives at most $2^k$ orders. On the actual path the corresponding order with skipping costs no more than the procedure. Apply Theorem~2 with $m=2^k$ and $g=0$. A random seed simply fixes such a procedure.

Consequently a constant-factor guarantee over this class requires a linear allowance of adaptive tests. Here the allowance is a cap over all inputs. In particular, if $k=O(\log n)$ the lower construction still has polynomially many terms and width $O(\log n)$. No restriction on computation or storage is needed.

\lab{Ordered decision diagrams.} For a fixed order, scanning with free skips visits exactly the tests in a reduced ordered binary decision diagram. At each residual function the first relevant variable has distinct cofactors. The other earlier variables have equal cofactors and disappear under reduction. Induction gives the assertion. With no size constraint, an adaptive tree can likewise be represented by a free diagram by omitting repeated queries and merging identical subtrees, and a free diagram can be unfolded into a tree. Thus even on polynomial-size monotone DNF the worst ratio between minimum average path lengths for ordered and free diagrams has order $n/\log n$. This says nothing about their numbers of nodes.

\lab{Scope.} Greiner et al.~\cite{greiner} study linear strategies that skip unhelpful tests. Butler et al.~\cite{butler} study average path length. In the permutation rounds of Agarwal et al.~\cite{rounds}, later permutations can depend on earlier observations. Our corollary bounds the number of individual tests before commitment. Theorem~1 limits the number of terms, while Theorem~2 varies the freedom to choose orders. Neither gives the full joint dependence on all these parameters.
\newpage
\section{Finite cases and scope}
The distinction between a permutation and a tree appears even in
$f=(x_1\wedge x_2)\vee(x_3\wedge x_4)$. The tree can leave the first pair as soon as it finds a zero. If the first test is zero, the remaining conjunction costs $3/2$ on average. If it is one, the residual function is $x_2\vee(x_3\wedge x_4)$. Testing $x_2$ first costs $7/4$ in expectation, whereas starting with $x_3$ or $x_4$ costs $9/4$. Thus $A=1+(3/2+7/4)/2=21/8$.

Every order pays for two tests. If these are a pair, the probability of continuing is $3/4$, and otherwise it is $3/4$ as well, since only two zeros decide the latter case. After three tests one pair has been seen and the other has one tested variable. The remaining test is needed exactly when the complete pair failed and the single observed variable was one. Thus $B=2+3/4+3/8=25/8$.

\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Variables & 1 & 2 & 3 & 4 & 5\\
\midrule
Monotone tables & 3 & 6 & 20 & 168 & 7,581\\
Maximum $B/A$ & 1 & 1 & 1 & $25/21$ & $53/43$\\
\bottomrule
\end{tabular}
\end{center}

\lab{Checks and limits.} The \href{https://github.com/OneMoreCupOfCoffee/monotone-dnf/releases/tag/v2}{supplement} computes both costs for every labelled monotone truth table through five variables by two methods. It also checks both menu costs on every nonconstant monotone table through four variables for $m=1,2$ and $g=0,1$. For the example above $C_{1,0}=21/8$, whereas $B_{2,0}=41/16$. The latter can exploit knowledge of the input.

Lean proves the finite separations in Sections~7--8, including the DNF expansions, exact adaptive plans and uniform lower bounds, and checks the tree cutoffs for $g=0$. The interpretation of these finite statements, parameter rounding and asymptotic conclusions are written arguments. Only selected estimates in Sections~2--4 are formalized. Theorem~1 is asymptotic and gives no practical crossover size.

See also \"Unl\"uyurt~\cite{review} for sequential testing, Kane~\cite{kane} for monotone addressing and random selectors, and Li et al.~\cite{li} for worst-case bounds with whole batches charged.

{\small

\lab{Contributions.} Nicholas Beauchamp directed the investigation. OpenAI Codex developed the proofs, text, code and formalizations. Anthropic Claude reviewed the original term-count argument and reported independent computations. No human mathematical verification or priority determination is claimed.
}
\end{document}